\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[sc]{mathpazo}

\usepackage{microtype}
\usepackage[a4paper,textwidth=156mm,textheight=237mm,centering,
            headheight=15pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage{booktabs,array,fancyhdr,xcolor}
\definecolor{ink}{HTML}{153B50}
\definecolor{link}{HTML}{125875}
\usepackage[colorlinks=true,allcolors=link,bookmarksnumbered=true,
            pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={Deterministic discrete logarithms in finite fields via lattice Gaussian sums},
  pdfauthor={Kaiyi Zhang},pdfsubject={Discrete logarithms in finite fields},
  pdfkeywords={discrete logarithm, finite field, lattice Gaussian, polynomial space, partial Poisson summation}}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}

\newcommand{\F}{\mathbb F}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\norm}[1]{\lVert#1\rVert}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\cH}{\mathcal H}

\newcommand{\cB}{\mathcal B}

\newcommand{\tpose}{^{\mathsf T}}
\newcommand{\tref}[1]{Theorem~\ref{#1}}
\newcommand{\lref}[1]{Lemma~\ref{#1}}
\newcommand{\sref}[1]{Section~\ref{#1}}
\newcommand{\code}[1]{\texttt{\small #1}}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\im}{im}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\small\scshape\color{ink}Preprint v2.4\quad{\upshape\textperiodcentered}\quad 16 December 2026}\par
\vspace{1.15em}
{\LARGE\bfseries\color{ink}Deterministic discrete logarithms in finite fields\\[.22em]
via lattice Gaussian sums\par}
\vspace{1.05em}
{\large Kaiyi Zhang}\par
\vspace{.14em}
{\itshape Tsinghua University}\par
\end{center}
\begin{abstract}
For $q=p^m$, we give a deterministic classical algorithm for discrete
logarithms in $\mathbb F_q^\times$ using $L_q[1/2,2\sqrt6]$ bit
operations and $(\log q)^{O(1)}$ working bits in the worst case.
The algorithm performs no smoothness tests and requires no search for
smooth integers or polynomials. The analysis is unconditional and uses
no smoothness assumptions or estimates.

Given the field in a polynomial basis and nonzero $g,h$, the algorithm
returns the least nonnegative $x$ with $g^x=h$ or determines that no
such $x$ exists. Both bounds are uniform in the characteristic and
extension degree. No factorization of $q-1$ is required.

We count solutions in a prefix of the exponent range and lift the
count to characteristic $q$. Short polynomial multipliers reduce its
recovery to one scalar evaluation per auxiliary prime. A continuous
decomposition of the digit intervals lets a family of Gaussian centers
share one lattice enumeration. We apply Poisson summation on a selected
sublattice and integrate a quadratic exponential at each enumerated
point. A recursion over faces of a cube recovers all required moments
before a final scalar evaluation. A companion Lean development proves
correctness and a weighted operation bound for both the uniform and
adaptive degree rules. The bit-time and peak-space bounds are proved
by hand.
\end{abstract}
\section{Introduction}\label{sec:intro}

A geometric sum tests whether a candidate exponent solves a discrete
logarithm. Summing that test over an initial interval of exponents
counts the solutions there. The resulting sum can have nearly $q^2$
terms in a field of size $q$. We show how to recover the count in
subexponential time while keeping only polynomially many bits in
memory. The difficulty is to compress the arithmetic and the analytic
parts of the sum at the same time.

\begin{theorem}\label{thm:main}
Let $p$ be prime and $f\in\F_p[Y]$ monic and irreducible of degree
$m\ge1$. Put $q=p^m$, $n=\ceil{\log_2 q}$, $\ell=\log_2 n$ and
$X=\sqrt{n\ell}$. Given $p,f$ and $g,h\in(\F_p[Y]/(f))^\times$ in
the power basis, a uniform deterministic multitape Turing machine
returns the least integer $x\ge0$ with $g^x=h$, or returns $\bot$
if $h\notin\langle g\rangle$. Its worst-case bit time $T$ and
working space $S$ in bits satisfy, as $n\to\infty$,
\begin{equation}\label{eq:main}
 \log_2 T\le 2\sqrt6\,X+\sqrt6\,\sqrt{n/\ell}\,\log_2\ell
                       +O(\sqrt{n/\ell}),\qquad S=n^{O(1)}.
\end{equation}
The constants are absolute.
\end{theorem}

The field presentation is a promise. Integers and coefficient
representatives are given in binary. For $m=1$ the input can simply
be $p,g,h$. We use $L_q[1/2,c]$ to denote
$\exp((c+o(1))\sqrt{\ln q\,\ln\ln q})$ in an upper bound.
Thus~\eqref{eq:main} gives $L_q[1/2,2\sqrt6]$ time.
We use analytic smoothing of interval indicators. The argument
places no restriction on the prime factors of any group order.
The algorithm uses no factor base or relation search.

\subsection{Relation to earlier work}

Sulmone and Jarvis~\cite[Theorem~1.1]{sj} give a deterministic
$2^{O(n/\sqrt{\log n})}$-time, polynomial-space algorithm for all
finite fields. We use the restricted geometric sum of their
Lemma~2.1, with the ratio inverted. In small characteristic the count
can wrap in the field. We count in a ring of characteristic $q$,
which lets us recover the full integer count for every prefix.
Liu, Zhang and Ren~\cite[Theorem~1.1]{lzr} give a conditional
deterministic subexponential bound for prime fields via Boolean
tensor contraction. Our estimate uses neither of these works'
bounds on the cost of counting.

Adleman and DeMarrais~\cite{ad} already treated arbitrary finite
fields. Their heuristic analysis gives an expected running time of
$L_q[1/2,O(1)]$. The distinction here concerns the guarantee as well
as the range of fields. We bound the time and workspace on every
promised input, with no estimate for the density of smooth elements.

For a prescribed primitive base in a prime field, the randomized
algorithm of Pomerance~\cite[Theorem~4.2]{pom} gives an expected
$L_p[1/2,\sqrt2]$ preprocessing bound and a smaller subsequent cost
per logarithm. The number field sieve gives a heuristic
$L_p[1/3,O(1)]$ bound~\cite{gordon}. Faster randomized algorithms
in fixed characteristic include the quasi-polynomial algorithm of
Kleinjung and Wesolowski~\cite{kw} and the sub-quasi-polynomial
bound of Cogentic~\cite{cogentic}. Our interest is in a uniform
deterministic worst-case guarantee for arbitrary nonzero bases.
Explicit polynomial expressions for logarithms go back at least to
Wells~\cite{wells} and Meletiou~\cite{meletiou}.

Our analytic subproblem is related to the computation of Riemann
theta functions. For a fixed period matrix, Deconinck et
al.~\cite[Theorem~3]{theta} use one set of summation indices for
an entire family of arguments after extracting the exponential
growth. Elkies and Kieffer~\cite[Theorem~1.4]{ek} give a dimension-dependent
bound that is quasi-linear in precision for reduced input at fixed
dimension. In our application
the dimension grows with the field size. We need a bound on the
entire enumeration tree, uniform over a region of centers, and
must also integrate the contribution of every retained point.
Sections~\ref{sec:lattice} and~\ref{sec:integration} track the
dimension and workspace costs of these two steps.

An earlier version of this work~\cite{previous} obtains
$L_q[1/2,\sqrt6]$ time with $2^{O(\sqrt n)}$ working bits.
Its signed-digit search interpolates a ball cutoff at high precision,
and its theta duplication stores exponentially many translates.
The present version changes both steps. It retains the multiplicative
lift and the block reconstruction of~\cite{previous}.

\subsection{Where the exponent comes from}\label{sec:overview}

Take $d\sim c\sqrt{n/\ell}$ digits on each side of the geometric
sum. The bound on the bit length of a lifted coefficient contains
the square of the radix $B=2^{\ceil{n/d}}$. At most
$2^{(2/c+o(1))X}$ auxiliary primes of at most this size suffice.
At each prime a Fourier inversion leaves at most one bilinear sum
per frequency and per pair of digit boxes.

The key analytic step is to give a whole family of Gaussian centers
one common enumeration tree. There are $O(\log B+\log n)$ scales per
axis. Once a scale and an endpoint have been chosen on each axis,
the centers vary in an integral. Partial Poisson summation yields a
lattice in dimension $D=2d$. We can truncate the sum on this lattice
uniformly over the relevant centers. At each leaf we integrate the
exponential of a quadratic over a cube. A direct expansion into
monomials would be too expensive. A recursion using intermediate
faces of the cube takes only $2^{O(D)}\poly(n)$ bit operations.

\begin{table}[ht]
\centering
\caption{Leading coefficients of upper bounds for $\log_2$ of the
indicated quantities, in units of $X$. We suppress $o(1)$ terms.}
\label{tab:cost}
\smallskip
\begin{tabular}{@{}lrl@{}}
\toprule
Quantity & Coefficient & Source\\
\midrule
Auxiliary prime cutoff & $2/c$ & Two radices in the height\\
Arithmetic outside the bilinear sums & $6/c$ & Scans and explicit CRT\\
Number of bilinear sums & $4/c$ & Primes and frequencies\\
Groups per bilinear sum & $c$ & One scale per digit\\
Work per group & $c/2$ & Reduction and enumeration\\
\bottomrule
\end{tabular}
\end{table}

The last three costs in Table~\ref{tab:cost} multiply. Adding the
arithmetic cost gives the coefficient $\max\{6/c,4/c+3c/2\}$,
minimized at $c=\sqrt{8/3}$. We make the arithmetic reduction precise
in Sections~\ref{sec:search}--\ref{sec:fourier}. Sections~\ref{sec:windows}--\ref{sec:integration}
give the analytic algorithm. Section~\ref{sec:cost} accounts for bit
time and peak space, and Section~\ref{sec:evidence} discusses the
formal proofs and numerical checks. Appendix~\ref{sec:reduction}
includes the lattice reduction bound needed here.

\section{Counting solutions by digit prefixes}\label{sec:search}

Let $M=q-1$, and write $[a]_b$ for the representative of $a\bmod b$
in $[0,b)$. For $0\le U\le M$ put
\begin{equation}\label{eq:query}
 \cH(U)=\#\{0\le i<U:g^i=h\}.
\end{equation}
If $\cH(M)=0$, there is no solution, since $g^M=1$. Otherwise
bisect the interval with endpoints $l=0$ and $u=M$, maintaining
$\cH(l)=0<\cH(u)$. When $u=l+1$, the desired answer is $l$.
This takes at most $1+n$ counts and polynomially many additional bit
operations. Even when $g=h=1$, we have $\cH(U)\le U<q$.

\subsection{An exact count in characteristic \texorpdfstring{$q$}{q}}

The count in~\eqref{eq:query} need not be less than $p$. For example,
in $\F_4$ with $g=h=1$, two matching exponents give a count of zero
in the field. Write $f=Y^m-\sum_{i<m}a_iY^i$ with $0\le a_i<p$, let
$F$ be the integer lift in this form, and put
\[
 R=(\Z/q\Z)[Y]/(F),\qquad \rho:R\longrightarrow\F_q .
\]
Here $\rho$ reduces the coefficients modulo $p$. Since $F$ is monic,
$R$ is free over $\Z/q\Z$ with basis $1,Y,\ldots,Y^{m-1}$ and
$\ker\rho=pR$. In particular, $R$ has characteristic $q$.
This is the Galois ring of characteristic $p^m$ and residue degree
$m$. The section below selects its Teichm\"uller
representatives~\cite[Chapter~14]{wan}. We give the power formula
explicitly to account for its cost and to explain why a prefix
count survives reduction.

\begin{lemma}\label{lem:lift}
For $u\in\F_q$ choose any lift $V$ in $R$ and set $\widehat u=V^q$.
This gives a well-defined multiplicative section of $\rho$. In $R$,
\begin{equation}\label{eq:filter}
 \sum_{0\le i<U}\sum_{0\le j<M}
       (\widehat g^{\,i}\widehat h^{-1})^j=-\cH(U)\cdot1 .
\end{equation}
\end{lemma}
\begin{proof}
If $V-W\in p^sR$ for $s\ge1$, the binomial theorem gives
$V^p-W^p\in p^{s+1}R$. Iterating $m$ times gives independence of
the lift. Multiplicativity follows by taking a product of lifts,
and $\rho(V^q)=u^q=u$. Thus $\widehat u^M=1$ for $u\ne0$.
Every $V$ with nonzero residue is a unit, since for a lift $V'$ of
$\rho(V)^{-1}$ we have $(VV')^q=1$. In particular $\widehat u-1$ is
a unit if $u\ne1$. The inner sum is therefore zero for $g^i\ne h$,
and equals $M\cdot1=-1$ otherwise.
\end{proof}

\subsection{Lifting only the digit bases}\label{sec:bases}

Fix $1\le d\le n$ and put $B=2^{\ceil{n/d}}$. Write $i$ and $j$
using $d$ digits $x_a$ and $y_b$, respectively, in radix $B$ with
the least significant digit first. We use $0\le a,b<d$.
Let $[v]_R$ denote the polynomial of degree less than $m$ representing
$v\in R$ with coefficients in $[0,q)$. Form the $s=d^2+d$ bases
\begin{equation}\label{eq:bases}
 U_{ab}=[\widehat g^{\,B^{a+b}}]_R,\qquad
 V_b=[(\widehat h^{-1})^{B^b}]_R .
\end{equation}
They are nonzero after reduction to $\F_q$. Repeated squaring in $R$
computes them in polynomial bit time. In particular one may use
$\widehat h^{-1}=\widehat h^{M-1}$. The integer polynomial
\begin{equation}\label{eq:Z}
 Z(Y)=\sum_{0\le i<U}\sum_{0\le j<M}
         \prod_{a,b<d} U_{ab}(Y)^{x_a y_b}
         \prod_{b<d}V_b(Y)^{y_b}
\end{equation}
maps to the left side of~\eqref{eq:filter}. We never expand it.
Set
\begin{equation}\label{eq:E}
 E=d^2B^2+dB,\qquad K=(m-1)E.
\end{equation}
The sum of the exponents in a summand is bounded by $E$, so
$\deg Z\le K$ and $\norm Z_1\le q^2(mq)^E$, where
$\norm{\cdot}_1$ is the sum of absolute coefficient values.

Each range of digit vectors is a disjoint union of at most $d$ boxes.
For $i<U$, fix the most significant digit at which $i$ differs from
$U$. More significant digits agree, the chosen digit lies in the
initial interval below the corresponding digit of $U$, and lower
digits are free. Discard empty intervals and apply the same rule
to $j<M$. We obtain at most $d^2$ boxes $\cB$ of dimension $D=2d$,
each containing at most $q^2$ integer points. Every side is an
integer interval of length at most $B$.

\begin{example}
Let $q=7$, $g=2$, $h=4$, $U=3$ and $d=2$, so $B=4$.
In increasing digit order the bases are
$U_{00}=U_{01}=U_{10}=U_{11}=2$ and $V_0=V_1=2$.
For $i=0,1,2$ the exponent of $2$ in~\eqref{eq:Z} is
$(i+1)(y_0+y_1)$. The three row sums modulo $7$ are $0,0,6$.
The recovered count is one, with exponent $2$. This example
illustrates the distinction between lifting a digit base once and
lifting every power after reduction in the field.
\end{example}

\section{One scalar evaluation per auxiliary prime}\label{sec:reconstruction}

A polynomial value at one root generally does not determine a remainder
of degree less than $m$. Our goal is narrower. Modulo $q$ the remainder
is known to be a scalar, and we need just one coordinate after multiplying
by a suitable polynomial. We construct that multiplier as a product of
short vectors, each imposing the desired identity at a small block of
primes. The product may be large. Only its reductions are ever computed.

\begin{proposition}\label{prop:blocks}
Let $R_0=(E+1)(n+1)^{10}$ and fix a prefix $0\le U\le q-1$. For $n\ge32$ the count
in~\eqref{eq:query} can be recovered from values $Z(t_r)\bmod r$
at one point for each of at most $R_0$ distinct odd primes $r\le R_0$,
$r\ne p$. All digit bases are nonzero at the chosen points modulo $r$.
Apart from the scalar evaluations, the procedure takes
$R_0^3\poly(n)$ bit time and $\poly(n)$ working bits. Each scalar
evaluation is called only once.
\end{proposition}

\subsection{A shift with enough roots}

For an integer $0\le\nu<R_0$ write
\[
 F_\nu=F-\nu q,\qquad A_\nu=\max\Big\{1,\nu q+\sum_{i<m}a_i\Big\},
 \qquad z=Z\bmod F_\nu .
\]
Remainders here are taken in $\Z[Y]$. The new polynomial defines the
same rings modulo $p$ and modulo $q$. For all $u\ge0$,
$\norm{Y^u\bmod F_\nu}_1\le A_\nu^u$, by induction using the
monic relation to decrease the degree. Thus
\begin{align}
 \norm{z}_1 &\le q^2(mq)^E A_\nu^K <2^H, \label{eq:height}\\
 H&=1+2n+E\ceil{\log_2(mq)}+K\ceil{\log_2 A_\nu}. \notag
\end{align}
For polynomials $U,V$ of degree less than $m$ the same argument gives
\begin{equation}\label{eq:growth}
 \norm{UV\bmod F_\nu}_1\le
       A_\nu^{2m-2}\norm{U}_1\norm{V}_1 .
\end{equation}

Call an odd prime $r\le R_0$, $r\ne p$, usable for $\nu$ if
$F_\nu$ has a root $t_r$ modulo $r$ at which every digit base is nonzero.
Use the least such root. Assign $r$ a credit of $\floor{\log_2 r}$ bits.
For the selected shift we will use the parameters
\begin{equation}\label{eq:thresholds}
 D_0=m+\ceil{\log_2 m}+(2m-2)\ceil{\log_2 A_\nu},\qquad
 h_0=2mD_0,\qquad G_0=2m(H+3).
\end{equation}
We give explicit bounds to avoid an unspecified input threshold.

\begin{lemma}\label{lem:supply}
For $n\ge32$ some shift has at least
$G_0+h_0+\ceil{\log_2 R_0}$ usable primes and therefore at least
that many bits of credit.
\end{lemma}
\begin{proof}
Since $B\le2^n$ and $d,m\le n$, we have $E+1\le4n^2 2^{2n}$
and $\ceil{\log_2 R_0}\le14n$. Also $A_\nu\le 2R_0q$.
Consequently $\ceil{\log_2 A_\nu}\le16n$,
$D_0\le34n^2$ and $H\le20(E+1)n^2$. These give
\[
 G_0+h_0+\ceil{\log_2 R_0}\le128(E+1)n^3
\]
uniformly over all shifts.

Write $u=\floor{R_0/2}$. The elementary inequalities
$4^u/(2u+1)\le\binom{2u}{u}\le(2u)^{\pi(2u)}$ follow by taking
the largest binomial coefficient and by bounding the contribution
of each prime power in the factorial valuation difference by one.
Since $2u-\log_2(2u+1)\ge R_0/2$, we get
$\pi(R_0)\ge R_0/(2\log_2 R_0)\ge R_0/(28n)$.
Discard $2,p$, primes $r\le 2s(m-1)$, and primes annihilating
any of the $s$ bases as polynomials. For the last exclusion take
one nonzero coefficient of each base. Each is less than $q$ and
accounts for at most $n$ primes. The exclusions total at most
$2+2s(m-1)+sn\le7n^3\le R_0/(56n)$.

For each remaining $r$, at least $r/2$ points $t\in\F_r$ avoid all
base zeros. The map $t\mapsto F(t)/q$ in $\F_r$ has fibers of size
at most $m$. Thus at least $r/(2m)$ residue classes of $\nu$ make
$r$ usable. Each occurs at least $\floor{R_0/r}\ge R_0/(2r)$ times.
Averaging over shifts, some $\nu$ admits at least
\[
 \frac{R_0}{224mn}\ge\frac{(E+1)n^8}{224}\ge128(E+1)n^3
\]
usable primes. This proves the claim.
\end{proof}

Search shifts in order, using trial division and direct root scans.
For each shift take primes in increasing order and close a block as soon
as its credit reaches $h_0$. Stop successfully at the first block
boundary where the cumulative credit reaches $G_0$. An incomplete block
loses less than $h_0$ bits, so \lref{lem:supply} guarantees success.
Let $W$ denote the product of the primes in a block, and $P$ the
product over all retained blocks. Then
\begin{equation}\label{eq:blocksize}
 2^{h_0}\le W,\qquad
 \log_2 W\le 2(h_0+\ceil{\log_2 R_0}),\qquad P\ge 2^{G_0}.
\end{equation}
The upper bound follows from $\log_2 r\le 2\floor{\log_2 r}$.
In particular each $W$ has polynomial bit length. For $n<32$ one may
use direct search if no shift succeeds.

A convenient variant for formalization credits just one bit per
prime. Take $1+\floor{G_0/h_0}$ blocks of exactly $h_0$ primes each.
The supply proof gives enough distinct primes, and now
$2^{h_0}\le W\le R_0^{h_0}$, still of polynomial bit length.
The rest of the reconstruction only uses the lower bounds on $W$
and $P$, together with polynomial storage per block.

\subsection{Local multipliers}

For a block, combine its roots by the Chinese remainder theorem (CRT)
to get $T_W\bmod W$. The polynomial
\[
 C_W(Y)=\frac{F_\nu(Y)-F_\nu(T_W)}{Y-T_W}\pmod W
\]
is monic of degree $m-1$. Use integer representatives of its coefficients,
with leading coefficient one. Identify polynomials of degree less than $m$
with their coefficient vectors. Consider the rank $m$ lattice with basis
\begin{equation}\label{eq:multlattice}
 W,\ WY,\ \ldots,\ WY^{m-2},\ C_W.
\end{equation}
For $m=1$ this list consists only of $C_W=1$.

\begin{lemma}\label{lem:mult}
One can compute, in polynomial bit time per block, a vector $U_W$
of~\eqref{eq:multlattice} that is nonzero in $\F_q$ and satisfies
\begin{align}
 (Y-t_r)U_W&=0\pmod{(F_\nu,r)}\quad(r\mid W,\ r\text{ prime}),\label{eq:annihilate}\\
 A_\nu^{2m-2}\norm{U_W}_1&\le W^{1-1/(2m)}. \label{eq:small}
\end{align}
\end{lemma}
\begin{proof}
Take the first vector of a deterministic LLL-reduced basis with
parameter $3/4$~\cite{lll}. Every vector in the lattice satisfies
\eqref{eq:annihilate}, since $F_\nu(T_W)=0\bmod W$. The determinant
has absolute value $W^{m-1}$, prime to $p$. Thus the first vector has
a coefficient nonzero modulo $p$. Its degree is less than $m$, so it
remains nonzero in the field.

If $l_i$ are the Gram--Schmidt lengths, then
$l_{i+1}^2\ge l_i^2/2$. Their product is $W^{m-1}$. Consequently
\[
 \norm{U_W}_1\le\sqrt m\, l_1
 \le\sqrt m\,2^{(m-1)/4}W^{1-1/m}.
\]
Multiplying the prefactor by $A_\nu^{2m-2}$ gives at most $2^{D_0}$,
which is at most $W^{1/(2m)}$ by~\eqref{eq:blocksize}. LLL takes
polynomial bit time on this input, as recalled in Appendix~\ref{sec:reduction}.
\end{proof}

\begin{example}[A repeated root]
Take $p=2$, $m=2$ and $F_0=Y^2-Y-1$. Modulo $5$ the polynomial
has a double root at $3$. The divided difference is $Y+2$ and
$(Y-3)(Y+2)=F_0-5$. Thus $Y+2$ annihilates $Y-3$ in the auxiliary
quotient. In fact its own square vanishes there. Yet its image
in $\F_4$ is $Y\ne0$. This is the local identity used in a block,
independent of the size condition~\eqref{eq:small}.
\end{example}

Define
\[
 A=\prod_W U_W\bmod F_\nu,\qquad L=A z\bmod F_\nu .
\]
Both are integer polynomials of degree less than $m$. Iterating
\eqref{eq:growth} starting from $z$ and using \eqref{eq:small} gives
\begin{equation}\label{eq:center}
 \norm{L}_1<2^H P^{1-1/(2m)}\le P/8.
\end{equation}
Modulo $(F_\nu,p)$ the product $A$ is nonzero, since the quotient is
a field. Choose $j$ such that $a_j'=[Y^j]A$ is prime to $p$.
The scalar $c=[Y^j]L$ then satisfies
\begin{align}
 c&\equiv -a_j'\cH(U) \pmod q,\label{eq:answer}\\
 c&\equiv a_j' Z(t_r)\pmod r \quad(r\mid P,\ r\text{ prime}).\label{eq:scalar}
\end{align}
The first relation follows from~\eqref{eq:filter}. For the second,
$Z(Y)-Z(t_r)$ is divisible by $Y-t_r$. Its product with $A$ vanishes
modulo $(F_\nu,r)$ by~\eqref{eq:annihilate}. This also explains why
only one scalar value at each prime is needed, even at a repeated root.

\subsection{Recovering a signed coordinate without storing the modulus}

\begin{proof}[Proof of Proposition~\ref{prop:blocks}]
We apply the explicit CRT~\cite[Section~2]{bs} to the signed coordinate.
For each retained prime let $P_r=P/r$ and compute
$u_r=[a_j' Z(t_r)P_r^{-1}]_r$. The inverse is taken modulo $r$.
By~\eqref{eq:scalar} there is an integer $w$ with
\[
 \sum_{r\mid P} u_rP_r=c+wP,
 \qquad
 \sum_{r\mid P} \frac{u_r}{r}=w+\frac cP,
\]
where all sums over $r\mid P$ run over primes. Take
$t=\ceil{\log_2(8R_0)}$ and sum
$2^{-t}\floor{2^t u_r/r}$ instead. The total one-sided truncation
error is at most $1/8$. By~\eqref{eq:center} the nearest integer to
the truncated sum is exactly $w$, for either sign of $c$. Accumulate
$\sum u_rP_r\bmod q$ in the same pass and subtract $wP\bmod q$.
Finally output $[-c(a_j')^{-1}]_q$ using~\eqref{eq:answer}.

The search scans at most $R_0$ shifts,
$R_0$ candidate primes per shift and $R_0$ trial points or divisors
per candidate. A first pass over the retained blocks computes $A\bmod q$
and $P\bmod q$ and selects $j$. For each target prime $r$, rescan the
blocks, regenerating the same LLL vectors with fixed tie rules. Multiply
and reduce modulo $(F_\nu,r)$ to obtain $a_j'\bmod r$, and compute
$P_r$ modulo $r$ and modulo $q$ by omitting $r$. These rescans use
only bases and roots. Evaluate $Z(t_r)\bmod r$ once, outside the
rescan. Each pass costs $R_0^2\poly(n)$ bit operations and there are
$O(R_0)$ passes. A block, all counters and both CRT accumulators have
polynomial bit length. This proves the bound.
\end{proof}

\begin{remark}[Prime fields]\label{rem:prime}
For $m=1$ take $A=1$, $c=Z$ and omit shifts and lattices.
Use distinct odd primes $r\ne p$ dividing none of the $s$ integer
bases. The bases exclude at most $sn$ primes. Stop at $H+3$ bits
of retained credit and apply the same streaming CRT.
\end{remark}

\section{One bilinear sum per box and frequency}\label{sec:fourier}

Write $\ee(u)=\exp(2\pi\ii u)$. Fix a retained prime $r$, put $\kappa=r-1$
and $b=n+\ceil{\log_2 r}$. Test each nonzero residue as a candidate
generator of $\F_r^\times$ by multiplying until the first return to one.
Cyclicity guarantees a generator $w$. One more traversal gives logarithms
$\alpha_{ij},\beta_j$ to base $w$ of $U_{ij}(t_r),V_j(t_r)$ modulo $r$.
This takes $O(r^2+rs)$ modular operations or comparisons and polynomial
space. Store only the logarithms of the $s$ bases. There is no need to
factor $\kappa$.

At the point $t_r$ each product in~\eqref{eq:Z} is $w^{P(x,y)}$
modulo $r$, with $P(x,y)=x\tpose\alpha y+\beta\tpose y$.
For one box $\cB$ and $0\le t<\kappa$ put
\[
 f_u=[w^u]_r,\qquad F_t=\sum_{u=0}^{\kappa-1}f_u\ee(-tu/\kappa),\qquad
 S_t=\sum_{(x,y)\in\cB}\ee\big(tP(x,y)/\kappa\big).
\]
Here and below a sum over a box runs over its integer points.
Orthogonality of roots of unity gives the integer identity
\begin{equation}\label{eq:inverse}
 \sum_{(x,y)\in\cB} f_{[P(x,y)]_{\kappa}}=\frac{1}{\kappa}\sum_{t=0}^{\kappa-1}F_tS_t .
\end{equation}
The left side modulo $r$ is exactly the contribution of this box.
Because $|\cB|\le q^2$, both $|F_t|$ and $|S_t|$ are at most $2^{2b}$.
Absolute errors at most $2^{-20b}$ in each factor change the average by
at most $2^{1-18b}+2^{-40b}<1/2$. Thus exact dyadic multiplication
and addition followed by rational division and rounding the real part
recover the integer. Sum the resulting integers modulo $r$. Each
$F_t$ can be evaluated by successive multiplication by $w$ modulo $r$,
approximating the phases to absolute error $2^{-24b}$. For example,
use a dyadic grid with $24b+2$ fractional bits and appropriate guard
bits. The accumulation and final rational division then have
polynomial bit length.

The Lean implementation also permits a common \emph{rational}
denominator for the negative transform. It uses a Taylor expansion
with at most $J=24b+34$ terms for each unit root and the same
rational approximation $\pi'$ to $\pi$ throughout the scan.
All reduced phase arguments in turns have denominator dividing $\kappa$.
If $v_0$ is the denominator of $\pi'$, the real and imaginary
denominators of every partial sum divide $(\kappa v_0)^J J!$.
This integer has polynomial bit length. The $S_t$ values use
a common binary denominator, so the products in~\eqref{eq:inverse}
also share a polynomial-bit denominator.

It remains to compute $S_t$. Reduce $A=t\alpha/\kappa$ and $v=t\beta/\kappa$
entrywise modulo one. The following proposition is the main analytic
estimate. The polynomial in the time bound has fixed degree independent
of the dimension.

\begin{proposition}\label{prop:sum}
Let $1\le d\le n$, $D=2d$, $B=2^{\ceil{n/d}}$, $n\le b=O(n)$ and
$b\ge3$. Put
\begin{equation}\label{eq:precision}
 \mu=128(b+1),\qquad \lambda=b+D\ceil{\log_2\mu}.
\end{equation}
For a box with nonempty integer sides in $[0,B)$ and polynomial-bit
rational $A,v$ as above, the sum
\begin{equation}\label{eq:target}
 S=\sum_{(x,y)\in\cB}\chi(x,y),\qquad
 \chi(x,y)=\ee(x\tpose A y+v\tpose y)
\end{equation}
can be computed to absolute error $2^{-20b}$ in polynomial working
space and bit time at most
\begin{equation}\label{eq:timeper}
 2^{O(D)}\poly(n)
   (\log_2 B+\log_2\mu)^D
   \left(\sqrt D+\sqrt{\lambda/D}\right)^D.
\end{equation}
\end{proposition}

We give the proof in the next three sections. All errors are absolute
complex errors. To place a complex approximation within $2^{-t}$ of its
target on a common grid, we can first obtain error $2^{-t-3}$ and
round each component to $t$ fractional bits. The additional error is
at most $2^{-t}/\sqrt2$. Thus we never have to decide whether a
transcendental input is exactly at a rounding tie.

\section{A continuous decomposition of digit intervals}\label{sec:windows}

For each digit we approximate an interval by a sum of integrals of
Gaussians. The width is fixed within each integral. This will allow
us to choose one lattice and one enumeration radius before doing any
integration. We keep the notation and parameters of
Proposition~\ref{prop:sum}. We will repeatedly use
\begin{equation}\label{eq:gaussmass}
 \sum_{j\in\Z}e^{-\pi(j-a)^2/s^2}\le 1+s\qquad(s>0,\ a\in\R).
\end{equation}
Indeed, each superlevel set is an interval containing at most one
more integer than its length. Integrate over the level.

\subsection{The endpoint correction}

Put
\[
 G_{s,a}(x)=e^{-\pi(x-a)^2/s^2},\qquad
 \rho_s(x)=s^{-1}G_{s,0}(x),\qquad
 \Phi(z)=\int_{-\infty}^z e^{-\pi t^2}\,dt.
\]
Write a nonempty side as $I=\Z\cap(\alpha,\alpha+L)$, with
$\alpha\in\Z+1/2$, $1\le L\le B$ integral, and $\alpha'=\alpha+L$.
Define
\[
 E_s(x)=\Phi((x-\alpha)/s)-\Phi((x-\alpha')/s).
\]
Let $A_*$ be the least power of two satisfying $A_*^2\ge\mu$.
Take $s_j=L2^{-j}$ and $J=\ceil{\log_2(2A_*L)}$. Then
$1/(4A_*)<s_J\le1/(2A_*)$. For $u\ge0$, translation of the Gaussian
tail gives $\Phi(-u)\le e^{-\pi u^2}/2$. Using the distance to the
half-integer endpoints we obtain
\begin{equation}\label{eq:windowerror}
 \norm{E_{s_J}-\mathbf1_I}_{\ell^1(\Z)}
 \le 2\sum_{j\ge0}e^{-\pi(j+1/2)^2/s_J^2}
 \le 8e^{-\pi A_*^2}<2^{-\mu}.
\end{equation}
Replace every indicator by this approximation and extend the sum
in~\eqref{eq:target} to $\Z^D$. Telescoping the product gives error
at most $D(B+1)^{D-1}2^{-\mu}<2^{-26b}$, since
$D\log_2 B\le2(n+d)\le4n$.

Expand
\begin{equation}\label{eq:scales}
 E_{s_J}=E_L+\sum_{j=1}^J(E_{s_j}-E_{2s_j}),\qquad
 E_L(x)=\int_0^1G_{L,\alpha+Lt}(x)\,dt .
\end{equation}
For an endpoint $e$ put $\epsilon_\alpha=1$ and
$\epsilon_{\alpha'}=-1$. The differences have the representation
\begin{equation}\label{eq:correction}
 E_s(x)-E_{2s}(x)
 =\frac1{\sqrt3}\!
 \sum_{\substack{e\in\{\alpha,\alpha'\}\\\sigma=\pm1}}\!\epsilon_e\sigma
 \int_0^\infty\!\!\int_0^\infty
 e^{-\pi(t+u)^2/3} G_{s,e+\sigma st}(x)\,dt\,du .
\end{equation}
To verify it, let $H$ denote the positive half-line indicator.
Completing a square gives $\rho_1*\rho_{\sqrt3}=\rho_2$. Since
$\rho_1*H=\Phi$, we have
\[
 \Phi(z)-\Phi(z/2)=\rho_1*(H-\Phi(\cdot/\sqrt3))(z).
\]
The function in parentheses is odd away from zero. At $t>0$ it
equals $3^{-1/2}\int_0^\infty e^{-\pi(t+u)^2/3}\,du$.
Separating the two half-lines and substituting $z=(x-e)/s$ gives
\eqref{eq:correction}.

There are at most $1+4J$ choices of an integral on this axis.
All widths lie between $1/(2\mu)$ and $B$, because $A_*<2\sqrt\mu$.
Call the first integral in~\eqref{eq:scales} coarse and each integral
in~\eqref{eq:correction} fine. Select one per axis. Write $u$ for
the vector of all integration variables, with components $(t_i,u_i)$
on a fine axis and $t_i$ on a coarse axis. Its dimension $s'$ lies
between $D$ and $2D$.

\subsection{A joint budget for the integration variables}\label{sec:cells}

Let $\Delta=\floor{\sqrt{\lambda/(2D)}}\ge1$. Leave the coarse
intervals intact and divide each fine half-line into intervals of
length $\Delta$, indexed by $j=1,2,\ldots$ with upper endpoint $j\Delta$.
Endpoint conventions are immaterial for integration. Denote by $H$
the vector of all upper endpoints, including the coarse ones. Retain
exactly the rectangles $\mathcal R$ satisfying
\begin{equation}\label{eq:cells}
 \norm H^2\le1024\lambda .
\end{equation}
A choice of integrals and a retained rectangle will be called a group.

\begin{lemma}\label{lem:cells}
The total error from the omitted rectangles is less than $2^{-100\lambda}$.
For fixed integral choices, at most $2^{15D}$ rectangles are retained.
They can be traversed in $2^{O(D)}\poly(n)$ bit time and polynomial space.
\end{lemma}
\begin{proof}
On any omitted rectangle,
$\norm u\ge\norm H-\sqrt{2D}\Delta>31\sqrt{\lambda}$.
Take the absolute integration weights from~\eqref{eq:scales}
and~\eqref{eq:correction} and multiply by $e^{\pi\norm u^2/6}$.
The weighted coarse mass is at most $e^{\pi/6}<2$. On a fine axis
the mass for one choice is bounded by
\[
 \frac1{\sqrt3}\int_{t,u\ge0} e^{-\pi(t+u)^2/6}\,dt\,du
 =\frac3{\pi\sqrt3}<1 ,
\]
since $t^2+u^2\le(t+u)^2$. Thus all choices together cost at most
$2+4J\le5\mu$ per axis. By~\eqref{eq:gaussmass} the Gaussian sums
contribute at most $(1+B)^D$ uniformly. This proves absolute
integrability, justifies interchanging the sums and integrals and
bounds the total error by
\[
 (1+B)^D(5\mu)^D e^{-961\pi\lambda/6}<2^{-100\lambda}.
\]

To count rectangles, let $j$ be the vector of fine indices of length
$k\le2D$. Since $\lambda<8D\Delta^2$,
\[
 \sum_{i=1}^k j_i^2\le8192D,\qquad
 \sum_{i=1}^k j_i\le128D
\]
by Cauchy--Schwarz. For $r_0=65/64$,
even allowing zeros gives the bound
\[
 r_0^{128D}\left(\sum_{a\ge0}r_0^{-a}\right)^k
 \le \left((65/64)^{128}\,65^2\right)^D<2^{15D}.
\]
The same bound holds for feasible prefixes. Generate the coordinates
in order with a running squared budget. The next upper index follows
by integer division and square root. Only the current prefix and its
loop counters are stored.
\end{proof}

Since $\log_2 B\le n+1$, the total number of groups is at most
\begin{equation}\label{eq:groups}
 2^{15D}(1+4\ceil{\log_2(2A_*B)})^D
 \le 2^{15D}(5\mu)^D\le2^{4\lambda}.
\end{equation}
The first expression in~\eqref{eq:groups} will be used for time
and the last for precision.

\section{One lattice enumeration for a family of centers}\label{sec:lattice}

Collect the widths in positive diagonal matrices $S_x,S_y$ and
the centers in $a,b'$ for $x,y$, respectively.
At a fixed integration point the sum over the digits is
\begin{equation}\label{eq:gaussianbox}
 \sum_{x,y\in\Z^d}
 e^{-\pi(\norm{S_x^{-1}(x-a)}^2+\norm{S_y^{-1}(y-b')}^2)}
 \ee(x\tpose A y+v\tpose y).
\end{equation}

\subsection{Two Poisson formulas}

Use the Fourier transform with kernel $\ee(-\ip{\xi}{x})$.
Poisson summation in $y$ replaces its inner sum by
\[
 \det S_y\sum_{z\in\Z^d}
 e^{-\pi\norm{S_y(z-A\tpose x-v)}^2}
 \ee\big(-\ip{b'}{z-A\tpose x-v}\big).
\]
Consequently~\eqref{eq:gaussianbox} equals $(\det S_y)\Theta$ with
\begin{align}
 F_0&=\begin{pmatrix} S_x^{-1}&0\\-S_y A\tpose&S_y\end{pmatrix},
 &c&=\binom{-S_x^{-1}a}{-S_y v},&
 \xi&=\binom0{-S_y^{-1}b'},\notag\\
 \Lambda&=F_0\Z^D,
 &\Theta&=\sum_{w\in\Lambda+c}e^{-\pi\norm w^2}\ee(\ip{\xi}{w}) .
 \label{eq:theta}
\end{align}
Both series converge absolutely. The lattice depends only on the
widths and $A$. Varying a center changes the shift or the frequency.

A very dense lattice can make direct enumeration impractical even
in a small ball. We apply Poisson summation on a sublattice.
For the unshifted case with zero frequency see Tran~\cite[Eq.~(4.6)]{tran}. Fix a basis $b_1,\ldots,b_D$
of $\Lambda$ and a split $0\le k\le D$. Let $L$ be the lattice of
the first $k$ columns, $P$ the orthogonal projection onto its span,
$P^\perp=I-P$, and $L^*$ its dual in that span. Representatives of
the cosets modulo $L$ are
\[
 \mathcal T=\left\{c+\sum_{i>k}z_i b_i:z_i\in\Z\right\}.
\]
Apply Poisson summation on each $t+L$, writing a point there as
$P^\perp t+(Pt+y)$ with $y\in L$. The result is
\begin{equation}\label{eq:partial}
 \Theta=\frac1{\vol L}
 \sum_{t\in\mathcal T,\ w\in L^*}
 e^{-\pi(\norm{P^\perp t}^2+\norm{w-P\xi}^2)}
 \ee\big(\ip{\xi}{P^\perp t}+\ip{w}{Pt}\big).
\end{equation}
The second term in the phase comes from translating the Poisson
kernel. Changing the representative adds an integer to that term.
The projection $t\mapsto P^\perp t$ is injective on $\mathcal T$ by
basis independence. The real Gaussian arguments form a translate of
the orthogonal sum $(P^\perp\Lambda)\oplus L^*$. This gives absolute
convergence and covers both extreme splits, with the zero-dimensional
covolume equal to one.

\subsection{Choosing a split}\label{sec:split}

Write $g_i$ for the Gram--Schmidt lengths of the basis. Equip the
projected suffix with its projected basis, and the dual of the prefix
with its dual basis in reverse order. Their lengths are respectively
\begin{equation}\label{eq:lengths}
 g_{k+1},\ldots,g_D\qquad\text{and}\qquad
 g_k^{-1},\ldots,g_1^{-1}.
\end{equation}
Indeed, for a column basis $C=XR$ with orthonormal $X$ and upper
triangular $R$ with positive diagonal, the reversed dual is
$C^\vee J=C(C\tpose C)^{-1}J=(XJ)(J(R^{-1})\tpose J)$, where $J$
reverses the column order.

An HKZ basis is size-reduced and at each position its orthogonal
length is the shortest nonzero length in the lattice obtained by
projecting away the preceding columns. Size reduction keeps the
Gram--Schmidt coefficients off the diagonal in $[-1/2,1/2]$ by
subtracting earlier columns with integer multipliers.
We need both lists in~\eqref{eq:lengths} to be concatenations of
segments with the following two properties. Each segment consists
of the orthogonal lengths of an HKZ basis, and every initial product
within that segment is at least one.

\begin{lemma}\label{lem:split}
Such a basis and split can be found with at most $D+1$ HKZ reductions,
in $2^{O(D)}D^{D/2}\poly(n)$ bit time and polynomial space.
\end{lemma}
\begin{proof}
HKZ-reduce the current rank-$s$ lattice, obtaining $C$ with orthogonal
lengths $u_i$. Let $t$ be the first index minimizing
$p_i=\prod_{j=1}^i u_j$ for $0\le i\le s$, including $p_0=1$.
Compare the rational squares. If $t=0$, return $C$ and split zero.

Otherwise recurse on the reversed dual of the first $t$ columns.
If the recursive result is $C'$ with split $j$, replace the first $t$
columns by the reversed dual of $C'$ and return split $t-j$.
The replacement is unimodular within the original prefix. The new
projected suffix lengths begin with the recursive reversed dual prefix
lengths and end with $u_{t+1},\ldots,u_s$. This final segment is
projected HKZ and has initial products $p_{t+i}/p_t\ge1$. The new
reversed dual prefix has the recursive projected suffix lengths.
This proves the desired properties by induction.

For $t>0$, the first-minimum rule implies $p_t<1$, so the next
lattice has covolume $1/p_t>1$. From the second call on, the rank
strictly decreases at every recursion. Appendix~\ref{sec:reduction}
proves the bit and workspace bounds for the successive rational
inputs and for each HKZ reduction.
\end{proof}

\subsection{Bounding all nodes of the tree}\label{sec:tree}

Write $h_1,\ldots,h_D$ for the concatenation of~\eqref{eq:lengths}.
For every $\theta\ge\sqrt D$ we have
\begin{equation}\label{eq:penalty}
 \prod_{i=1}^D\max(1,\theta/h_i)\le\theta^D,\qquad
 \prod_{i=1}^D(1+\theta/h_i)\le(2\theta)^D.
\end{equation}
To see this, work in one segment. Its initial run of entries at most
$\theta$ has product at least one. Partition the rest into blocks
starting at each entry greater than $\theta$. In a block of length
$l$ with entries $w_1,\ldots,w_l$, the first projected vector is
shortest in the sublattice of the block. Minkowski's theorem applied
to an open cube of side $2w_1/\sqrt l$ gives
$w_1^l\le l^{l/2}\prod_{i=1}^l w_i$. Hence
\[
 \prod_{i=1}^l\max(1,\theta/w_i)
 =\frac{\theta^{l-1}w_1}{\prod_i w_i}
 \le l^{l/2}(\theta/w_1)^{l-1}\le\theta^l .
\]
This proves the first bound. The second follows term by term.

Enumerate a shifted ball of radius $R_*$ from the last coefficient
to the first. At each level the squared distance already used by
the suffix is a sum of terms $h_i^2(z_i-a_i)^2$, where $a_i$
depends on the shift and later coefficients. The possible next
integers form a closed interval, found by clearing denominators
and taking an integer square root. An empty interval costs one test.

Take $\theta=\max(\sqrt D,R_*/\sqrt D)$. At any fixed level a
partial vector with projected length $u\le R_*$ contributes at most
$e^{\pi D}e^{-\pi u^2/\theta^2}$ to the node count. Sum this
majorant over all integer suffixes, eliminating the earliest
remaining index first by~\eqref{eq:gaussmass}. Including internal
nodes and the root, the count is at most
\begin{equation}\label{eq:nodes}
 (D+1)e^{\pi D}\prod_i(1+\theta/h_i)
 \le (D+1)e^{\pi D}(2\theta)^D .
\end{equation}
The same argument, reserving half of a Gaussian exponent for decay,
bounds the sum of $e^{-\pi u^2}$ over all complete points with
$u>R_*$ by
\begin{equation}\label{eq:tail}
 e^{-\pi R_*^2/2}\prod_i(1+\sqrt2/h_i)
 \le e^{-\pi R_*^2/2}(2\sqrt D)^D .
\end{equation}
The estimates are uniform in the shift. Only a single branch of
the tree is stored. All reference shifts used below are rational.
With polynomial-bit input and bases, the nonzero $h_i^2$ and their
inverses have polynomial bit length by minor bounds. Back substitution
bounds each coefficient by $2^{\poly(n)}$ times one plus the sum of
later absolute coefficients. Iterating over $D$ levels still gives
polynomial bit length. Recomputing the partial squared distance from
the rational data at each node costs $\poly(n)$ bit operations.

\subsection{Truncation independent of the centers}\label{sec:uniform}

As in uniform theta summation~\cite[Theorem~3]{theta}, the goal is
to retain a common set of indices while the center moves. Here the
two components of the shift lie in a projected lattice and a dual
lattice. We use one reference ball per group and charge its internal
nodes using~\eqref{eq:nodes}.

Take the left endpoint as reference center for each coarse term and
the selected endpoint for each fine term. In units of the width, the
displacement is $z_i=t_i$ or $\sigma_i t_i$, respectively.
Set $\alpha_0=(z_1,\ldots,z_d,0,\ldots,0)$ and
$\beta_0=(0,\ldots,0,z_{d+1},\ldots,z_D)$.
By~\eqref{eq:cells},
$\norm{\alpha_0}^2+\norm{\beta_0}^2\le1024\lambda$.
For fixed suffix coefficients and dual vector $w$, write $t_0,\xi_0$
for the reference values of $t,\xi$ in~\eqref{eq:partial}. At the
integration point they become $t_0-\alpha_0,\xi_0-\beta_0$. Define
\[
 X_0=P^\perp t_0,\qquad Y_0=w-P\xi_0,\qquad
 \phi_0=\ip{\xi_0}{X_0}+\ip w{Pt_0}.
\]
Use~\eqref{eq:nodes} once per group to enumerate
\begin{equation}\label{eq:ball}
 \norm{X_0}^2+\norm{Y_0}^2\le4096\lambda .
\end{equation}
The actual Gaussian vector
$(X_0-P^\perp\alpha_0,Y_0+P\beta_0)$ differs from its reference
by at most $32\sqrt\lambda$. Hence every omitted point has actual
length greater than $32\sqrt\lambda$, throughout the group.

To bound the amplification, put $C_*=4D(B+\mu)$. Directly from
\eqref{eq:theta} and
\[
 F_0^{-1}=\begin{pmatrix}S_x&0\\A\tpose S_x&S_y^{-1}\end{pmatrix}
\]
we have $\norm{F_0}_2,\norm{F_0^{-1}}_2\le C_*$, with operator
norms. The prefix columns are images under $F_0$ of independent
integer vectors. The latter have volume at least one by a nonzero
minor and Cauchy--Binet. Thus
\begin{equation}\label{eq:amplification}
 \frac{1}{\vol L}\le C_*^D\le 2^{4\lambda},\qquad
 \det S_y\le B^d\le 2^{2\lambda}.
\end{equation}
Here $C_*\le\mu^3 B$ and $D\log_2 B\le4n$.
By~\eqref{eq:tail} and the absolute mass estimate in
\lref{lem:cells}, the total omitted contribution is bounded by
\[
 (5\mu)^D 2^{6\lambda}(2\sqrt D)^D
       e^{-512\pi\lambda}<2^{-100\lambda}.
\]
For $R_*=64\sqrt\lambda$, the right side of~\eqref{eq:nodes}
is at most $2^{4\lambda}$. For instance $D+1,e^\pi\le\mu$,
$\lambda\le\mu^2$ and $2\theta\le\mu^2$. The sharper bound
\eqref{eq:nodes} itself will be used for running time.

\section{Integrating a quadratic exponential in polynomial space}
\label{sec:integration}

For one point in~\eqref{eq:ball}, subtract the reference phase
from the actual phase in~\eqref{eq:partial}. The increment is
\begin{equation}\label{eq:phase}
 \delta\phi=-\ip{\beta_0}{X_0}-\ip{Y_0}{\alpha_0}
                 +\ip{\beta_0}{P^\perp\alpha_0}.
\end{equation}
Indeed $\ip{\xi_0}{\alpha_0}=0$, since the two vectors have disjoint
supports. This cancellation removes a potentially large coefficient
from the part we integrate. We can reduce $\phi_0$ modulo one exactly.

Parameterize the rectangle $\mathcal R$ by the natural rational
affine map from $[0,1]^{s'}$, and let $f_0$ count the fine axes.
The point contributes
\begin{align}
 C\int_{[0,1]^{s'}}e^{\pi q_0(x)}\,dx,\qquad
 C&=\pm\frac{\det S_y\,\vol(\mathcal R)}{3^{f_0/2}\vol L}
      \ee(\phi_0),\label{eq:integral}\\
 q_0(x)&=-\norm{X_0-P^\perp\alpha_0}^2-\norm{Y_0+P\beta_0}^2
   -\sum_{i\ \mathrm{fine}}\frac{(t_i+u_i)^2}{3}
       +2\ii\,\delta\phi .\notag
\end{align}
The sign is the product of the endpoint signs $\epsilon_e\sigma$.
All projection matrices, squared volumes and coefficients of the
complex quadratic $q_0$ have rational real and imaginary parts of
polynomial bit length. The reference shifts are rational and the
displacements are affine in $x$.

Uniformly on the cube, $\operatorname{Re}q_0\le0$ and
\[
 |q_0|\le\big(96^2+2\cdot1024/3+2(64\cdot32+512)\big)\lambda
 <16384\lambda .
\]
In fact the actual Gaussian vector has length at most $96\sqrt\lambda$.
Cauchy--Schwarz bounds the two linear terms of~\eqref{eq:phase}
together by $64\cdot32\lambda$ and the cross term by $512\lambda$.
Also $\vol(\mathcal R)\le(32\sqrt\lambda)^{2D}\le\mu^{4D}$, so
$|C|\le2^{10\lambda}$ by~\eqref{eq:amplification}.

\subsection{Reduction to rational moments}

Compute dyadic approximations $\pi'$ and $C'$ to absolute error
$2^{-256\lambda}$ with $0<\pi'<4$. Set $p_0=\pi' q_0$ and
$E_N(z)=\sum_{j=0}^N z^j/j!$ with $N=2^{20}\lambda$.
On the segment joining $\pi q_0$ and $p_0$, and also from zero to
$p_0$, the exponential has modulus at most one. The fundamental
theorem of calculus and the integral Taylor remainder give
\begin{equation}\label{eq:Taylor}
 |e^{\pi q_0}-e^{p_0}|<2^{-240\lambda},\qquad
 |e^{p_0}-E_N(p_0)|
 \le\frac{(65536\lambda)^{N+1}}{(N+1)!}<2^{-2N}.
\end{equation}
For the adaptive rule let $H_*$ sum the absolute real and imaginary
parts of the coefficients of $q_0$, counting both entries of each
off-diagonal pair. Set $H=\min(H_*,16384\lambda)$ and
$N+1=\max(\ceil{24H},256\lambda)$. Since $H\ge\sup|q_0|$, the
Taylor error is at most $(4eH/(N+1))^{N+1}\le2^{-N-1}$.

For a homogeneous integrand, Lasserre~\cite[Theorem~2.4]{las}
reduces integration over a polytope to integration over its facets.
Here restriction to a face introduces linear and constant terms
even when the initial quadratic is homogeneous. We keep a sequence
of moments on each face and treat a singular quadratic without
perturbing its coefficients.

\begin{lemma}\label{lem:moments}
For a quadratic $p_0$ over $\Q(\ii)$ of polynomial bit length, with
$s',N=\poly(n)$ and $|E_N(p_0)|\le2$ on the unit cube, one can
compute the exact integral of $E_N(p_0)$ on that cube in
$2^{O(s')}\poly(n)$ bit time and polynomial working space.
\end{lemma}
\begin{proof}
We first derive recurrences, then show how to evaluate them without
storing a table of faces or accumulating unrelated denominators.
On a face $F$ with $l$ free variables write
\[
 p_F(x)=x\tpose A x+b\tpose x+c,\quad A=A\tpose,\qquad
 I_j(F)=\int_{[0,1]^l}p_F(x)^j/j!\,dx .
\]
The transpose is bilinear, with no conjugation. Set $I_{-1}=0$ and
use $I_{j,+}$ and $I_{j,-}$ for the $l$-vectors of moments on
the faces obtained by fixing one free coordinate to one or zero.
At a vertex the moments are $p_F^j/j!$.

\paragraph{When $b$ lies in the image of $A$.}
Choose a solution $2Az=b$. Put $M_j=\int x p_F^j/j!$ and $M_{-1}=0$.
Integrating the gradient of $p_F^j/j!$ and the divergence of
$x p_F^j/j!$ for $l>0$ gives
\begin{align*}
 I_{j,+}-I_{j,-}&=2A M_{j-1}+b I_{j-1},\\
 \mathbf1\tpose I_{j,+}&=(l+2j)I_j-b\tpose M_{j-1}-2c I_{j-1}.
\end{align*}
The second line uses $x\tpose\nabla p_F=2p_F-b\tpose x-2c$.
Eliminating $b\tpose M_{j-1}$ yields
\begin{equation}\label{eq:face1}
 (l+2j)I_j=\mathbf1\tpose I_{j,+}
    +z\tpose(I_{j,+}-I_{j,-})+(2c-z\tpose b)I_{j-1}.
\end{equation}

\paragraph{When $b$ is outside the image of $A$.}
Since $(\ker A)^\perp=\im A\tpose=\im A$, there is a $v$ with
$Av=0$ and $b\tpose v=1$. Integrating the directional derivative
$v\tpose\nabla(p_F^{j+1}/(j+1)!)$ gives
\begin{equation}\label{eq:face2}
 I_j=v\tpose(I_{j+1,+}-I_{j+1,-}).
\end{equation}
Both formulas apply at $j=0$. Although~\eqref{eq:face2} raises the
moment index, it lowers the dimension. Use fixed pivot choices
and set free variables to zero when solving the linear systems.

\paragraph{A divide-and-conquer sum over paths.}
Let $I(F)$ contain the moments for $0\le j\le N+s'-l$. The index
limit allows all the child moments required in~\eqref{eq:face2}.
Forward substitution in~\eqref{eq:face1}, or direct use of
\eqref{eq:face2}, gives $I(F)=\sum_G T_{F,G}I(G)$ over codimension-one
subfaces. The matrices have at most $N+s'+1$ rows or columns.
Substitute the fixed coordinates directly into $p_0$. The minor
bounds for linear systems give polynomial bit lengths for each
local solution. The scalar triangular recurrence has polynomial
length, with denominators dividing products of those of its
individual steps. Thus each edge matrix can be constructed exactly
in polynomial bit time.

For $G\subseteq F$ let $P(F,G)$ be the sum of the ordered products
of matrices along all paths of successive faces from $F$ to $G$.
At dimension difference $a=0,1$, take the identity or the single
edge matrix. Otherwise every path has a unique intermediate face
$H$ after $\floor{a/2}$ steps, giving
\begin{equation}\label{eq:middle}
 P(F,G)=\sum_H P(F,H)P(H,G).
\end{equation}
There are $\binom{a}{\floor{a/2}}$ choices because the newly fixed
values are specified by $G$. The two children are computed sequentially.
The number of operations obeys a bound of the form
$T(a)\le 2^a(2\max_{j\in\{\floor{a/2},\ceil{a/2}\}}T(j)+O(1))$.
Along each branch the dimension differences add to $O(a)$, so this
takes $2^{O(a)}$ matrix operations. For the full cube multiply
the resulting path sums by the corresponding vertex vectors and
sum over the $2^{s'}$ vertices. This avoids enumerating $(s')!$
orders for fixing the coordinates.

\paragraph{Exact arithmetic with bounded memory.}
A sum of rational matrices could accumulate denominators from all
the paths. Instead, scan the $3^{s'}$ faces and take $h$ at least
the maximum exponent of two dividing any reduced denominator of a
real or imaginary component of an edge matrix or vertex vector.
Scale every such matrix and vector by $2^h$. The remaining
denominators are odd, and therefore invertible in $\Z/2^K\Z$.
Each full path has $s'$ edges and one terminal vector. Its scale
is always $2^{h(s'+1)}$.

Let $D_{\mathrm{in}}$ be a positive common denominator of the components of the
coefficients of $p_0$. The degree of $E_N(p_0)$ is at most $2N$.
Integrating a monomial coordinate by coordinate shows that
\[
 D_0=D_{\mathrm{in}}^N N!((2N+1)!)^{s'}
\]
clears the final integral into $\Z[\ii]$. We only need this
denominator bound, without expanding the monomials. Run the
recursion in $(\Z/2^K\Z)[\ii]$, with
$K=h(s'+1)+\ceil{\log_2 D_0}+4$. Sum the root moments and multiply
by $D_0$ in that ring. The exact scaled components have absolute
value at most $2D_0\,2^{h(s'+1)}<2^{K-1}$. Taking centered integer
representatives and dividing by $D_0\,2^{h(s'+1)}$ recovers the
exact integral. All bit lengths are polynomial. The recursion keeps
only polynomially many matrices live at any time.
\end{proof}

\subsection{Applying the scalar after integration}\label{sec:defer}

The dyadic approximation $\pi'$ may have a much larger denominator
than any coefficient of $q_0$. Putting it into $p_0$ at the outset
raises that denominator to the power $N$ in the modulus bound.
We describe an alternative that keeps it out of the face calculation.
The result at a given degree and scalar is exactly the same.

Write $s=s'$ and apply the face recurrences to $q_0$ alone. Let
$I_j$ denote the resulting root moments. Choose a positive common
denominator $S$ for the real and imaginary components of the
coefficients of $q_0$. Write $\eta$ for the total binary shift along
a path, equal to $h(s+1)$ under the common scaling above. Put
\[
 U=\operatorname{lcm}(1,\ldots,2N+1),\qquad
 Q_j=2^\eta U^s S^j j!,\qquad z_j=Q_j I_j .
\]
Each variable has degree at most $2j$ in $(S q_0)^j$. Integrating
each monomial therefore shows that $z_j\in\Z[\ii]$ and $Q_j\mid Q_N$.
The same traversal gives the residues of $2^\eta I_j$ for all $j$.
Multiplying row $j$ by $U^s S^j j!$ gives $z_j$ modulo the chosen
power of two.

Cancellation makes a bound for the final Taylor sum insufficient
for decoding its individual terms. Put $H_0=\ceil{H_*}$. For
$0\le j\le N$,
\[
 |I_j|\le H_0^j/j!\le\min\{(1+H_0)^N,e^{H_0}\}\le2^G,
 \qquad G=\min\{N\ceil{\log_2(1+H_0)},2H_0\}.
\]
Thus $K=\floor{\log_2 Q_N}+G+3$ bits suffice to recover every
$z_j$ by centering. Both $G$ and $\log_2 Q_N$ are polynomially
bounded in the input length, even if $H_0$ is large.

For $\pi'=a/v$ with $v>0$, use binary splitting on $[0,N+1)$.
For $l<r$ store the numerator $P_{l,r}$ of
$\sum_{j=l}^{r-1}(a/v)^{j-l}I_j$ on denominator
$Q_{r-1}v^{r-1-l}$. A singleton stores $z_l$. At $l<t<r$,
aligning denominators gives
\begin{equation}\label{eq:splitmoment}
 P_{l,r}=P_{l,t}\prod_{j=t}^{r-1}(j S v)+a^{t-l}P_{t,r}.
\end{equation}
In particular,
\[
 \frac{P_{0,N+1}}{Q_N v^N}=\int_{[0,1]^s}E_N(\pi' q_0(x))\,dx,
 \qquad |P_{l,r}|\le (N+1)Q_N 2^G\max(1,|a|,v)^N .
\]
The inequality follows by bounding each scaled summand. All products
fit in polynomially many bits. This evaluation uses polynomial
time after the face traversal and preserves the bounds of
\lref{lem:moments}.

\subsection{Error and bit cost of one bilinear sum}

\begin{proof}[Proof of Proposition~\ref{prop:sum}]
Use \lref{lem:moments} for the Taylor integral. Multiply by $C'$ and
round the two components to $128\lambda$ fractional bits. Each
absolute error is at most
\[
 2^{-128\lambda}+2\cdot2^{-256\lambda}
       +2^{10\lambda}(2^{-240\lambda}+2^{-256\lambda})
 <2^{1-128\lambda}
\]
by~\eqref{eq:Taylor}. There are at most $2^{8\lambda}$ contributions
by~\eqref{eq:groups} and~\eqref{eq:nodes}. Add them exactly on this
fixed grid. Even the sum of absolute magnitudes is at most
$2^{8\lambda}(2^{10\lambda}+1)$. The total error, including interval
smoothing and the two truncations, is bounded by
\[
 2^{-26b}+2\cdot2^{-100\lambda}+2^{1-120\lambda}<2^{-20b}.
\]

The constant $C$ is a signed square root of a positive rational
times a phase known modulo one. Bisection with an initial power-of-two
bound suffices for the root. For instance, compute it and the phase
to $270\lambda$ fractional bits before forming $C'$. Machin's arctangent
formula for $\pi$ and Taylor series on bounded arguments for sine
and cosine attain these precisions in polynomial bit time. All
rational operations for one point are independent of other points.

The number of groups is $2^{O(D)}(\log_2 B+\log_2\mu)^D$ by
\eqref{eq:groups}. Within each, \lref{lem:split} and~\eqref{eq:nodes}
give at most $2^{O(D)}(\sqrt D+\sqrt{\lambda/D})^D\poly(n)$ bit
operations including reduction. Every leaf adds at most
$2^{O(D)}\poly(n)$ work since $s'\le2D$. This proves~\eqref{eq:timeper}.
The grouping, enumeration, modular integration and summation reuse
polynomial working space.
\end{proof}

\section{Total bit time and peak space}\label{sec:cost}

\begin{proof}[Proof of \tref{thm:main}]
For $q=2$ return zero. Otherwise take
\begin{equation}\label{eq:digits}
 d=\min\left(n,\ceil{\sqrt{\frac{8n}{3\ceil{\log_2 n}}}}\right),
 \qquad B=2^{\ceil{n/d}},\qquad D=2d .
\end{equation}
These quantities can be obtained by integer comparisons, including
when the radicand is a perfect square. Use the search of
\sref{sec:search}. Recover each prefix count by
Proposition~\ref{prop:blocks} and~\eqref{eq:inverse}, using
Proposition~\ref{prop:sum} for the positive-frequency sums.
If a shift search fails, use direct search in the field.
By \lref{lem:supply} this fallback can occur only for $n<32$. The estimates above imply exact rounding and recovery,
so the output is correct on every promised input.

Let $c=\sqrt{8/3}$ and $d_0=c\sqrt{n/\ell}$. Then
\begin{align}
 d&=d_0+O(1+d_0/\ell),&
 \log_2 R_0&=2n/d+O(\ell),\label{eq:asymptotics}\\
 b&=n+O(X),& \lambda&=n+O(X).\notag
\end{align}
The prime bound uses $R_0=(E+1)(n+1)^{10}$ with $E=d^2B^2+dB$.
In particular $\log_2 B+\log_2\mu=O(X)$ and
$D+\lambda/D=O(X)$. Hence~\eqref{eq:timeper} is at most
$2^{O(d)}X^{3d}\poly(n)$.

There are at most $R_0$ primes per count, $d^2$ boxes per prime
and $R_0$ frequencies per box. The shift search, block rescans,
generator tests and direct sums for $F_t$ cost
$R_0^3\poly(n)$ bit operations altogether. The rescans never
reevaluate a positive-frequency sum. Allowing for the $O(n)$
prefix queries gives
\begin{equation}\label{eq:total}
 T\le\poly(n)\left(R_0^3+R_0^2\,2^{O(d)} X^{3d}\right).
\end{equation}
Using $\log_2 X=(\ell+\log_2\ell)/2$ and $\ell=O(d_0)$,
\begin{align*}
 3\log_2 R_0&=(6/c)X+O(d_0),\\
 2\log_2 R_0+3d\log_2 X
   &=(4/c+3c/2)X+\tfrac32d_0\log_2\ell+O(d_0).
\end{align*}
Now $6/c<2\sqrt6$, $4/c+3c/2=2\sqrt6$ and $3c/2=\sqrt6$,
which proves the stated time bound. Finally $(\ln2)X$ is
$(1+o(1))\sqrt{\ln q\,\ln\ln q}$.

The lifted polynomial, product of all primes and global multiplier
appear in the proof only. Retain a block at a time, the current
small moduli, a polynomial number of digit bases and the signed CRT
accumulators. Each Fourier sum has a common polynomial-bit denominator. A traversal
stores its current indices, rational basis data and one path through
each recursion. The face calculation keeps its modulus and a polynomial
number of matrix entries. All stored objects have polynomial bit length
and are discarded or overwritten at the end of the corresponding
loop. A complete scan of any such workspace incurs only a polynomial
factor. This proves the time bound on sequential tapes and the
$n^{O(1)}$ peak space bound simultaneously.
\end{proof}

\section{Formal proofs and computational checks}\label{sec:evidence}

The proof of \tref{thm:main} is the mathematical argument above
together with Appendix~\ref{sec:reduction}. The accompanying
repository~\cite{code} contains the formalization in Lean
4~\cite{lean} with Mathlib~\cite{mathlib}, a Python implementation,
independent checks and timing records. The bit bounds are asymptotic
and the explicit precision constants are large.

\subsection{Scope of the formalization}\label{sec:lean}

The Lean theorem \code{DLog.DiscreteLog.solve\_correct} takes the
field presentation and two nonzero elements. It proves that the
streamed search returns a least solution or proves nonmembership.
The equivalent statement \code{DLog.DiscreteLog.coefficients} uses
polynomial divisibility, $f\mid g^j-h$, for reduced input
representatives. Neither statement takes an auxiliary prime list,
an order, a lattice basis or an accuracy oracle as input.

The proof has three parts.
\begin{itemize}
\item The arithmetic construction forms the lifted bases, finds
a shift and admissible roots, and computes the local multipliers
by rational LLL. The formal schedule uses the one-bit credit rule
in \sref{sec:reconstruction}. A streaming implementation regenerates
the same blocks. Its prefix counts agree with those of the original
field, by \code{DLog.DiscreteLog.count\_correct}.
\item The continuous expansion and both Poisson formulas lead to
a finite sum over retained cells and lattice points. The proof
uses exact integrals as intermediate values. The routine evaluated
at a point uses a rational quadratic, pivoted elimination, modular
face recursion and dyadic rounding. The theorem
\code{DLog.StreamTransform.refines} bounds the error against the
retained integral with the full lattice sum by $2^{-22b}$.
The formal cube uses two integration variables per digit, including
an unused variable of unit interval on each coarse axis.
\item \code{DLog.DiscreteLog.main} combines correctness with an eventual
$2\sqrt6+\varepsilon$ bound on the weighted work for every
$\varepsilon>0$, in natural logarithms. The charge uses the bisection
trace and the actual prime, box and phase data. It counts reduction
work, the subdivision traversal and the shifted enumeration tree,
allowing a face calculation even at internal nodes. The fixed
polynomial and singly exponential weights absorb local costs.
\end{itemize}

The alternative transform of \sref{sec:defer} is also formalized.
At a fixed degree, \code{MomentSplit.moments\_eq} identifies the
binary split with evaluation of the scaled Taylor integral. Changing
the degree can change a rounded intermediate value. The theorem
\code{DLog.MomentTransform.solve\_eq} instead identifies the two
final answers, using correctness and uniqueness of the least exponent.
\code{DLog.MomentTransform.main} proves the block and weighted work
bounds for the adaptive algorithm.

Lean also bounds several storage requirements. For $n\ge32$,
$\ceil{\log_2 W}\le1000(n+1)^4$ in the formal schedule. For
each frequency the signed partial sums on the $128\lambda$ grid
have numerators of absolute value at most $2^{146\lambda+1}$ per
component. The theorem \code{FaceHeight.main} gives an explicit
precision bound for the moment routine. If each numerator and
denominator in the real and imaginary parts of the rational input
coefficients is at most $2^L$ in absolute value, the selected exponent
of the power-of-two modulus is at most
$4096(s'+N+L+1)^9$, where $s'$ is the cube dimension and $N$ the
Taylor degree. The proof also bounds every transfer entry and vertex
moment. For the unscaled input of \sref{sec:defer},
\code{MomentWorkspace.payload\_le} bounds the bits for the pending
modular matrices and the result by $82080(s'+N+L+1)^{12}$ under
the same coefficient size convention. This counts an encoding of
the matrix entries. It excludes temporary arithmetic, indices and
the rest of the solver. The full multitape bit-time and peak-space estimates,
including the explicit remainder in~\eqref{eq:main}, are proved by
hand.

The rational transform and the prime-field solver
\code{DLog.StreamTransform.solve} are executable in Lean. The general
field wrapper uses noncomputable Mathlib operations on quotient rings.
Its theorem concerns the mathematically specified algorithm. The
Python implementation and measured runs are checked separately.
With Lean 4.33.1 the kernel replay covered 274 library modules and
ten supplementary modules. An audit of the library found 15,054
declarations, including 10,414 theorems, with no axioms beyond
\code{propext}, \code{Classical.choice} and \code{Quot.sound}.

\subsection{The reference implementation}\label{sec:short}

The implementation uses \eqref{eq:digits} and can tighten the
coefficient bound with actual base degrees and coefficient sums.
It doubles a trial prime cutoff until a shift succeeds. The same
averaging argument works for a cutoff between $R_0$ and $2R_0$.
The earlier searches cost at most a geometric sum of cubic bounds.
For a side with $L\le64\ceil{\log_2(b+1)}$ it uses one narrow
Gaussian centered at each integer of the side. With
$\eta=2^{-\ceil{\log_2\mu}}$, the $\ell^1$ error is at most
\[
 2L\sum_{k\ge1} e^{-\pi k^2/\eta^2}
 \le 2L\,e^{-\pi\mu^2}/(1-e^{-\pi\mu^2})<2^{-\mu}.
\]
There are $O(\log\mu)$ such choices per short axis and no moving
variables for that axis. The bounds on the width and mass still
apply.

When all axes are short there is no displacement. The code can
then use squared radius $64\lambda$. By~\eqref{eq:tail} and
\eqref{eq:amplification} the resulting tail, summed over all
choices, is at most
$(5\mu)^D2^{6\lambda}(2\sqrt D)^D e^{-32\pi\lambda}
<2^{-100\lambda}$. For this branch the arithmetic uses $128\lambda$
fractional bits for the factors and rounds each point to
$110\lambda$ fractional bits. The product error before rounding
per point is bounded by $2^{6\lambda+4-128\lambda}$ by
\eqref{eq:amplification}, replacing the reciprocal volume, unit phase
and Gaussian one at a time. Even $2^{8\lambda}$ such errors and
roundings fit in the accuracy budget. For a mixed box the implementation
uses~\eqref{eq:ball} and rounds the final sum to the same output grid.

For long axes, the Python program applies the transfers to scaled
moments $S^j j! I_j$ of the unscaled quadratic as in \sref{sec:defer}.
An additional binary shift per dimension clears powers of two
from the local denominators. Every path passes through the same
dimensions, so the total shift is independent of the path.

For $s\le4$ one can feed successive root orders directly to
\eqref{eq:splitmoment}. In layer $k$ a face with $l$ free variables
computes order $j=k-l$ when $0\le j\le N+s-l$. Visit lower dimensions
first. In~\eqref{eq:face1} the previous order on this face and the
same order on a child both belong to layer $k-1$. In~\eqref{eq:face2}
the next order on a child is already in layer $k$. Two layers use
at most $2\cdot3^4=162$ complex residue slots, independent of $N$.
\code{MomentLayers.root} verifies this scheduling argument given
the local recurrences. Larger dimensions use the middle-face split
to avoid storing all faces. On ten test cells, independent Lean and
Python calculations agreed exactly on 53 complex rational moments
and on evaluation at $-5/24$.

\subsection{What the experiments test}

The reconstruction test enumerated the scalar digit products directly
at the selected roots. For $q=2,3,4,5,7,8,9,11,13$ it checked all
423 ordered pairs of nonzero inputs against independent power tables.
There were 269 solvable pairs. Of 3,899 nonempty prefixes, ten had
positive counts divisible by $p$. These tests exercise the lift,
root selection, short multipliers, signed CRT and bisection.

We retain the short-axis runs of version 2.2 here and in
Tables~\ref{tab:timings} and~\ref{tab:storage}.
In $\F_4$ with $Y^2=Y+1$, base $Y$ and target $Y+1$, the counts for
prefix lengths $3,1,2$ were $1,0,0$, giving the least exponent two.
The computation used 38 scalar evaluations and 6,963 lattice sums.
The median wall time for three runs was 8.41 seconds.
For $\F_8$ with $Y^3=Y+1$ the target $Y^2+1$ gave exponent six
in 377.61 seconds. For $\F_9$ with $Y^2=2$ the target $2$ gave
exponent two in 156.97 seconds, again with base $Y$. The latter
two figures are single runs. All three examples used short axes.

\subsection{Checks with moving centers}\label{sec:checks}

\paragraph{Two complete sums.}
Fix the second axis at one, leaving
$\sum_{x=0}^{L-1}\ee(\alpha x+\beta)$. We checked every retained
integral in two complete sums. The checks use the same geometric
traversal with example-specific truncations and degrees. They use
Arb and Acb ball arithmetic~\cite{arb} through python-flint 0.9.0.
For each term, write $q_0=z_*+w$, centering the real and imaginary
ranges at their midpoints. Given $-\operatorname{Re}q_0\ge l\ge0$
and $|w|\le H$, the segment from $\pi z_*$ to $\pi q_0$ lies
in the half-plane $\operatorname{Re}z\le-\pi l$. Thus
\[
 |e^{\pi q_0}-e^{\pi z_*}E_{k-1}(\pi w)|
 \le e^{-\pi l}(\pi H)^k/k!.
\]
We used rational energy extrema and the affine phase to bound $H$,
selected $k$ by interval comparisons and evaluated the exact moments
of $w$ at $\pi$ in ball arithmetic. A separate calculation integrated
one coordinate with the error function and used complex ball
quadrature~\cite{quad} for the other. The enclosures overlapped
for all 19,201 integrated terms.

For $L=257$ we used $(\alpha,\beta)=(1/3,1/5)$ and a direct sum
as reference. For $L=2^{31}-1$ we used
$(\alpha,\beta)=(1,3)/(L-1)$. A full period then cancels, leaving
$\ee(\beta)$. The bounds in Table~\ref{tab:moving} include the
window error, omitted cells, lattice tails and terms bounded
directly by their minimum energy.

\begin{table}[ht]
\centering
\caption{Complete sums with one moving axis. The last column bounds
the absolute discrepancy from the reference after summation.}
\label{tab:moving}
\smallskip
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$L$ & Cells visited & Terms integrated & Moments & Discrepancy \\
\midrule
257 & 201,537 & 3,540 & 84,531 & $<2^{-280}$ \\
2,147,483,647 & 678,445 & 15,661 & 1,834,809 & $<2^{-1240}$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{One cell at the solver's precision.}
For the cell with $L=257$, $s_0=257/64$, $0\le t\le3$ and
$3\le v\le6$, the unscaled exponent is
$-s_0^2/9-(t+v)^2/3+2\ii s_0t/3$. Mapping to the unit cube gives
$C=s_0\sqrt{27}\,\ee(1/30)$ in~\eqref{eq:integral} and
$24H_*<256\lambda$ with $\lambda=36$. The adaptive rule in
\sref{sec:integration} gives $N=9,215$. We used 9,216 working
bits and 4,608 fractional output bits. A separate error-function
formula enclosed each component within half a grid unit of its
returned integer after scaling. The modulus selector gives
85,212,246 bits with $\pi'$ in the coefficients and 301,253 bits
with the scalar deferred. We ran only the smaller modulus.
With this same modulus, two fresh Python processes returned
identical integers. Peak resident memory was 4,125,932 KiB for
full face vectors and 363,924 KiB for the two layers. These
measurements include the interpreter and arithmetic temporaries.

\paragraph{Two moving axes.}
For sides 257 and 263 we checked 32 four-dimensional cells. An
independent expansion of just the coupling between two coordinates
$u,t$ gives products of lower-dimensional integrals. After absorbing
constant and linear terms the coupling is
$2\pi\ii c(u-1/2)(t-1/2)$ on the unit square. Its expansion through
order $k-1$ has error at most $(\pi|c|/2)^k/k!$ before the external
amplitude, since the remaining real exponent is nonpositive.
Each cell agreed with the separate calculation to absolute error
below $2^{-280}$. This check covers individual terms of the box.

\paragraph{Weighted inversion and search.}
For $r=7$ the length-257 sum of $[2\cdot3^x]_7$ is 900.
Three positive frequencies and conjugate symmetry recovered
$4\bmod 7$. To exercise the search with moving centers at small
sizes, a separate test forced a two-point digit through the
continuous branch. It checked all 13 nonzero ordered pairs over
$\F_3$ and $\F_4$, including 576 auxiliary residues and 35 nonempty
prefixes. The default rule treats such digits as short. We have
no complete two-long-axis sum or full solver timing with a naturally
long axis.

\subsection{Comparison on small prime fields}

Table~\ref{tab:timings} reports a separate set of complete solves.
The programs used CPython 3.12.12 on one logical CPU of an AMD Ryzen
7 7800X3D under WSL2. Other cores were active. The polynomial-space
program used python-flint 0.9.0. We timed initialization and search
in three fresh processes per input, excluding imports and independent
answer checks. All nine cases used short axes. For $2^x=12\bmod 23$,
the program evaluated $2{,}724{,}304$ lattice sums.

\newpage
\begin{table}[ht]
\centering
\caption{Median wall time per call. The prefix column is in seconds.
The three classical controls are in microseconds. Here $o$ is the
order of $g$ and $\bot$ denotes nonmembership.}
\label{tab:timings}
\smallskip
\small
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$p$ & $g$ & $h$ & $o$ & $x$ & Prefix (s) & BSGS ($\mu$s)
 & $\rho$, given $o$ ($\mu$s) & $\rho$, scan ($\mu$s)\\
\midrule
5 & 2 & 4 & 4 & 2 & 1.190 & 0.427 & 4.226 & 4.369 \\
7 & 2 & 4 & 3 & 2 & 1.442 & 0.426 & 2.472 & 2.594 \\
7 & 2 & 3 & 3 & $\bot$ & 2.783 & 0.506 & 0.254 & 0.376 \\
11 & 2 & 7 & 10 & 7 & 33.363 & 0.547 & 8.804 & 9.117 \\
11 & 3 & 5 & 5 & 3 & 33.568 & 0.471 & 2.623 & 2.794 \\
13 & 2 & 7 & 12 & 11 & 54.365 & 0.529 & 3.720 & 4.010 \\
13 & 3 & 2 & 3 & $\bot$ & 46.544 & 0.524 & 0.216 & 0.328 \\
23 & 2 & 12 & 11 & 10 & 468.163 & 0.595 & 2.471 & 2.761 \\
23 & 2 & 9 & 11 & 5 & 453.182 & 0.562 & 2.895 & 3.177 \\
\bottomrule
\end{tabular}
\end{table}

For each control we took the median of 21 batch averages over
4,096 calls each. Our controls adapt Algorithms~3.56 and~3.60
of~\cite{hac}. Baby-step giant-step (BSGS) rebuilds its table
using the bound $p-1$. The textbook rho algorithm assumes prime
order. Our Pollard rho control allows composite orders and restarts
on noninvertible collisions. It receives the exact order in one
experiment and computes it by successive powers in the other.
Both timings include the membership test, random starts and retries. On the
two insoluble inputs the membership test ends the calculation before
any random walk. The raw records, seeds and verification commands
are available in~\cite{code}.

\subsection{Operation counts and memory}

BSGS has the shortest median time on the seven soluble inputs in
Table~\ref{tab:timings}. Table~\ref{tab:storage} gives operation
counts and process memory for selected runs. One scalar evaluation
at a root can require many lattice sums, since the inversion uses
a separate sum for each box and frequency, with multiple Gaussian
choices per box. Memory is reused across those sums. The observed
resident set includes the interpreter and the numerical libraries.
The small fields give little information about asymptotic space use.

\begin{table}[ht]
\centering
\caption{Work and memory for complete short-axis solves. Evaluations
count calls to $Z(t_r)\bmod r$ over all prefixes. Peak RSS is the
largest recorded resident set size across the indicated trials.}
\label{tab:storage}
\smallskip
\small
\begin{tabular}{@{}rllrrrr@{}}
\toprule
$q$ & $g$ & $h$ & Trials & Evaluations & Lattice sums & Peak RSS (KiB)\\
\midrule
4 & $Y$ & $Y+1$ & 3 & 38 & 6,963 & 35,584 \\
8 & $Y$ & $Y^2+1$ & 1 & 250 & 1,161,846 & 51,796 \\
9 & $Y$ & $2$ & 1 & 115 & 370,928 & 47,360 \\
23 & $2$ & $12$ & 3 & 225 & 2,724,304 & 47,828 \\
23 & $2$ & $9$ & 3 & 189 & 2,393,028 & 48,128 \\
\bottomrule
\end{tabular}
\end{table}

\clearpage
\subsection{Limits of the measurements}\label{sec:limits}

To see the gap between evaluating a cell and solving a long-axis
instance, take $n=64$, $d=6$ and $b=66$.
Take two copies of the last digit box of $[0,2^{64}-1)$, with side
lengths $2048,2048,2048,2048,2048,511$ in \sref{sec:bases}. Here
$\lambda=234$, $\Delta=3$, and the two values of $J$ in
\sref{sec:windows} are 19 and 17. Put
\[
 G(z)=(1+76z)^{10}(1+68z)^2,\qquad
 V(z)=\sum_{k\ge1}z^{k^2}.
\]
The coefficient $[z^f]G(z)$ counts choices with $f$ fine axes.
Each coarse axis consumes one unit of the squared budget, while
each fine variable with index $k$ consumes $9k^2$. Thus
$G(1)\simeq3.49\cdot10^{22}$ choices give
\[
 \sum_{f=0}^{12}\big([z^f]G(z)\big)
 \sum_{0\le j\le(1024\lambda-12+f)/9}[z^j]V(z)^{2f}
 \simeq 3.24\cdot10^{65}
\]
retained rectangles for one frequency. This count uses truncated
polynomial products. We have no timing for a complete solve with such
long axes and infer no practical crossover point.

\subsection*{Reproduction and provenance}
The versioned materials in~\cite{code} separate the following checks.
From the repository root, use \code{make RESULT=dlog} followed by
one of the targets below. The records give the toolchain versions
and the individual commands.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Target & Scope \\
\midrule
\code{check-paper} & Rebuild the source archive and compare the PDF bytes.\\
\code{check-results} & Recompute the tables from recorded data.\\
\code{test} & Run the Python solver and benchmark tests.\\
\code{check-lean} & Build, audit dependencies and replay the proofs.\\
\code{check-moments} & Repeat the numerical checks in \sref{sec:checks}.\\
\bottomrule
\end{tabular}
\end{center}
The two resident memory measurements for the shifted cell are
separate runs. The numerical checks compare the computed integers
and enclosures. They impose no threshold on measured time or memory.

The author proposed the research objective. OpenAI Codex contributed
substantially to the algorithm design, mathematical derivations,
Lean formalization, experiment code, computational checks and drafting
of this manuscript.
This preprint and its LaTeX sources are distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The Lean development and software use the MIT License.

\clearpage
\appendix
\section{Exact lattice reduction in polynomial space}\label{sec:reduction}

We give the bounds used in \lref{lem:split}. Kannan's algorithm
\cite{kannan} admits a stronger time analysis by Hanrot and
Stehl\'e~\cite{hs}. We include a weaker estimate to specify the
space usage, the cost of internal nodes and the representation of
nested projected lattices. All basis transformations are integral
and unimodular. Ties are resolved in a fixed order.

\begin{proposition}\label{prop:hkz}
A rational column basis of rank $s$ and total binary length $l$
admits deterministic HKZ reduction, including the integer change
of basis, in $2^{O(s)}s^{s/2}\poly(l)$ bit operations and
$\poly(l)$ working bits.
\end{proposition}

\subsection{Size reduction and LLL}

Use Gram--Schmidt lengths $h_i$ and coefficients $\mu_{ji}$ for
$j>i$. All squared lengths and coefficients are rational.
To size-reduce a column $j$, process the earlier size-reduced columns
in decreasing order of $i$, subtracting the nearest integer multiple
of column $i$ at each step. The prefix lattices and $h_i$ are
unchanged. If the initial coefficients are bounded in magnitude
by $A$, the multipliers obey
\[
 |z_i|\le A+1+\tfrac12\sum_{i<k<j}|z_k|.
\]
Thus their bit lengths increase by at most $O(s)$ beyond the
size needed for $A$.

In LLL~\cite{lll}, after size reduction exchange an adjacent pair if
\[
 h_{i+1}^2+\mu_{i+1,i}^2 h_i^2<\delta h_i^2,
\]
and repeat until no exchange is possible. Use $\delta=3/4$.
At termination $h_{i+1}^2\ge h_i^2/2$, so
$h_1\le2^{(s-1)/2}\lambda_1$, where $\lambda_1$ is the shortest
nonzero length. Indeed the last nonzero coefficient of any integer
combination contributes at least its corresponding orthogonal length.

Let $G_i$ be the current Gram matrix of the first $i$ columns.
Fix a positive integer $\Delta_G$ clearing the initial Gram denominators. The
potential $\prod_{i=1}^s\det(\Delta_G G_i)$ remains a positive integer.
Size reduction preserves it, and each exchange multiplies it by
less than $\delta$, since just the $i$th prefix volume changes.
Its initial value has polynomial bit length by Hadamard's bound.
Thus there are polynomially many passes. Each $\Delta_G h_i^2$ is a ratio
of consecutive determinants individually bounded by the initial
potential. At the end of a size reduction the column lengths are
at most $\sqrt s\max_i h_i$, and an exchange preserves the set of
column lengths. These bounds and the multiplier inequality control
all intermediate column lengths by $2^{\poly(l)}$. Applying a left
inverse of the initial basis bounds the integral coordinates as well.
Rational elimination takes polynomial bit time, since after clearing
denominators its reduced entries are ratios of minors. This proves
the required LLL bit bound, also for the lattice in~\eqref{eq:multlattice}.

In rank two use $\delta=1$. On termination the second column is at
least as long as the first. If the second coefficient has absolute
value at least two, its perpendicular contribution alone is at least
$\sqrt3\,h_1$. For absolute value one, size reduction minimizes
the norm for that coefficient. Thus the first column is shortest.
If an exchange has $\tfrac34\norm{b_1}^2\le\norm{b_2}^2<\norm{b_1}^2$,
the next nearest multiplier is $0$ or $\pm1$, since
$2|\ip{b_1}{b_2}|\le\norm{b_1}^2$. Each of $b_1,b_1+b_2,b_1-b_2$
has length at least $\norm{b_2}$. Such an exchange can only be
the last, so the same polynomial bit bound holds.

\subsection{A recursive shortest-vector calculation}

\begin{proof}[Proof of Proposition~\ref{prop:hkz}]
The cases of rank at most two are settled above. For higher rank,
start with LLL. Project the suffix onto the orthogonal complement
of the first column, reduce that projection recursively to HKZ,
lift its unimodular changes to the suffix, and size-reduce.
Now $h_2$ is the projected shortest length. Test whether
$\norm{b_2}^2\ge3h_1^2/4$. If this fails, apply the rank-two
algorithm to the first pair and repeat the suffix reduction and test.

On failure, $b_1$ is not shortest, and a shortest vector has
nonzero projection. Hence $h_2\le\lambda_1$. By the two-dimensional
Minkowski bound the new first length satisfies
\[
 h'_1/\lambda_1\le\sqrt{2h_1 h_2}/\lambda_1
      \le\sqrt{2h_1/\lambda_1}.
\]
The logarithm to base two of the ratio starts at most $(s-1)/2$.
After $j$ failures it is at most $1+s/2^j$. Each failure also
multiplies the ratio by at most $\sqrt3/2$. Consequently there are
$O(\log(s+1))$ failures.

On success $h_2\ge h_1/\sqrt2$. Enumerate all nonzero vectors
of length at most $h_1$ by the backwards substitution of
\sref{sec:tree}. Keep just the best, favoring $b_1$ in a tie.
The coefficient vector of a shortest vector is primitive, since
otherwise division by the common divisor shortens it. If $b_1$ wins,
the basis is already HKZ. Otherwise extend the shortest coefficient
vector to an integer unimodular matrix by successive two-coordinate
B\'ezout steps. Change basis, run LLL and reduce the projected suffix
recursively once more. No LLL exchange can move the shortest first
column. Size reduction finishes the HKZ basis.

For the enumeration put $w_i=\sqrt2\,h_i/h_1$ for $i\ge2$.
The projected suffix is HKZ and $w_2\ge1$. Start a new block
at every entry at least one. In a block of length $j$ with
first entry $w$, the same cube bound as in \sref{sec:tree} gives
\[
 \prod_{\rm block}\max(1,1/w_i)
   =w/\prod_{\rm block}w_i\le j^{j/2}w^{1-j}\le s^{j/2}.
\]
Each level has at most $1+2h_1/h_i$ continuations per node. Thus
the entire tree has at most
$3(s+1)(1+2\sqrt2)^{s-1}s^{(s-1)/2}$ nodes. At this stage the basis
satisfies the LLL inequalities, including inside the HKZ suffix.
The enumerated coefficients obey
$|z_i|\le2^{s/2}+\tfrac12\sum_{j>i}|z_j|$ and have $O(s)$ bits.
The B\'ezout extension uses $O(s)$ small integer matrices and has
polynomial bit length.

It remains to control the nested rational projections. Let $s_0$
be the original rank and $B_0$ the largest original column norm.
Every recursive lattice is a projection of the original lattice.
The projected original columns generate it and have lengths at most
$B_0$. This remains true after any further prefix projection.
Hence each returned HKZ orthogonal length is at most $B_0$, and
each LLL output length $h_i$ is at most $2^{s_0/2}B_0$ by the
first-vector bound on its projected suffix. A failed test does not
increase the first length, and the new second orthogonal length is
$h'_2=h_1h_2/h'_1\le h_1$ since $h_2\le\lambda_1\le h'_1$.
The other orthogonal lengths are unchanged.

Represent each recursive input by lifts to the original lattice.
Keep the previously fixed first columns as a size-reduced prefix.
Reduce the lifts of the current input against that prefix only,
so their projections are unchanged. Before a rank-two exchange,
size reduction and the preceding orthogonal length bounds control
the column norms. The exchange preserves the larger norm of the pair
and leaves the other columns unchanged. A subsequent projection cannot increase
these norms. Including the components along the fixed prefix, the
lifts thus have norm at most $2\sqrt{s_0}\,2^{s_0/2}B_0$.
A left inverse of the
original rational basis then bounds its integer coordinates by
$2^{\poly(l)}$. Projecting away the fixed columns in a single
rational operation recovers the recursive input. This uniform
representation prevents any successive multiplication of bit bounds
by the depth. Within each call the local LLL and enumeration bounds
above apply to these polynomial-bit inputs. The lift of a returned
change of basis is also polynomial-bit, by expressing the reduced
basis in the input basis using a left inverse.

Apart from a fixed polynomial in the original input length, the
recursive cost satisfies
\[
 T_s\le C\log_2(s+1)T_{s-1}+C^s s^{s/2}
\]
for an absolute $C$. Since $\log_2(s+1)=O(\sqrt s)$, induction with
a sufficiently large exponential factor gives $2^{O(s)}s^{s/2}$.
The recursion and the enumeration store only their current paths,
local rational matrices and the best vector so far. This proves
the proposition.
\end{proof}

\subsection{Alternating primal and dual prefixes}\label{sec:rational}

We now control the successive inputs of \lref{lem:split}. The
initial orthogonal lengths of $F_0$ lie in $[1/C_*,C_*]$ by
the operator bounds of \sref{sec:uniform}. Suppose they lie in
$[1/H,H]$ at the start of a round. After size reduction all
columns have norm at most $\sqrt D H$. Thus every HKZ output length
is at most $\sqrt D H$ by projection. The first length is at least
$1/H$ by the last nonzero coefficient argument. For two adjacent
HKZ lengths, shortestness and size reduction give
$u_{i+1}^2\ge3u_i^2/4$. Thus all output lengths lie in
$[1/(2^D H),2^D H]$. Reversing and taking reciprocals preserves
this interval. Over at most $D+1$ rounds all lengths and their
reciprocals are bounded by $H_*=2^{D(D+1)}C_*$.

In orthonormal coordinates a size-reduced basis has the form
$\diag(u_i)T$ for an upper unitriangular $T$ with off-diagonal
entries at most $1/2$ in absolute value. The finite geometric series
in $I-T$ shows that $\norm T_2,\norm{T^{-1}}_2\le(D+1)^D$.
This applies to every prefix. The local outputs, their prefixes and
reversed duals, and the inverses on their spans, have operator norms
bounded by $H_*(D+1)^D$. The local inputs are the first basis or
one of these reversed duals. The integer change of basis and its
inverse in each round therefore have norm at most
$(H_*(D+1)^D)^2$.

For the rational denominators maintain a full basis of $\Lambda$
and a contiguous active block of columns. Write $C$ for that block
projected orthogonally away from all columns to its left. On alternate
rounds the local lattice has basis $C$ or $C^\vee J$. In a primal
round with output $CU$ multiply the active columns on the right by
$U$ and retain the first $t$ of them for the dual round. In a dual
round write the output as $A=C^\vee U$, absorbing the reversal in
$U$. Multiply the active columns on the right by $(U^{-1})\tpose J$,
so the projected result is $E=A^\vee J$. Retain the last $t$ columns
for the next primal round. Indeed, if $A_1$ consists of the first
$t$ columns of $A$, then $A_1\tpose E=(0,J_t)$. The orthogonal
complement of the first $s-t$ columns of $E$ inside its span is
the span of $A_1$. Projecting the remaining columns onto it gives
exactly $A_1^\vee J_t$.

Thus at every level the full basis is $F_0$ times a product of
at most $D+1$ integer matrices, each bounded as above after extension
by identity blocks. All integer entries have polynomial bit length.
From this basis, one orthogonal projection
$I-C_0(C_0\tpose C_0)^{-1}C_0\tpose$ for the left block $C_0$, and
at most one dualization, recover the local input. Minor bounds now
give polynomial bit length for its reduced rationals. This also
controls the returned basis. Proposition~\ref{prop:hkz} consequently
applies throughout \lref{lem:split} with a single polynomial overhead.

\clearpage
\begingroup
\phantomsection

\endgroup

\end{document}